\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,microtype,xcolor}
\definecolor{ink}{HTML}{18475B}
\usepackage[colorlinks=true,allcolors=ink]{hyperref}
\hypersetup{
  pdftitle={A $$23.501^k$$ Upper Bound for Three-Colour Ramsey Numbers and Uniform Off-Diagonal Improvements},
  pdfauthor={Mahmoud Fakhry}
}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\lean}[1]{\href{https://prove2.me/theorems/#1}{Lean statement}}
\newcommand{\mission}{\href{https://prove2.me/missions/Exponential_upper_bounds_for_diagonal_and_asymmetric_three-colour_Ramsey_numbers}{Prove2Me mission}}
\title{\color{ink}\bfseries A $23.501^k$ Upper Bound for Three-Colour\\[2pt]
   Ramsey Numbers and Uniform Off-Diagonal Improvements\vspace{3pt}}
\author{Mahmoud Fakhry\\[2pt]
  \small University of Nevada, Reno\\[2pt]
  \small\href{mailto:kfakhry@unr.edu}{\texttt{kfakhry@unr.edu}}}
\date{}
\begin{document}
\maketitle\par
\vspace{-24pt}
\begin{abstract}
\vspace{-5pt}
We prove that the three-colour diagonal Ramsey number is at most
$23.501^k$ for all sufficiently large $k$. The same argument saves a
factor of $e^{0.76769}$ per vertex removed from the three targets, up to
an absolute constant. When two targets equal $k$, a second estimate saves
a factor of $e^{0.095k}$ over the multinomial bound, uniformly in the third
target from $1$ to $k$. We obtain these bounds by varying the weights
in a neighbourhood induction according to the number of vertices already
chosen. Six affine estimates suffice for the uniform bound. The three theorems and their numerical certificates are formalized in Lean~4.
\end{abstract}

\section{The problem}

Write $R(a,b,c)$ for the least $v$ such that every red--blue--green
edge-colouring of $K_v$ contains a red $K_a$, a blue $K_b$ or a green
$K_c$. We allow the empty clique, so a zero target gives Ramsey number
zero. Put $R_3(k)=R(k,k,k)$. Partitioning the neighbours of one vertex
by colour and inducting on the sum of the targets gives
\[
 R(a,b,c)\le \binom{a+b+c}{a,b,c}
   =\frac{(a+b+c)!}{a!\,b!\,c!}.
\]
On the diagonal this gives exponential base $27$. Balister et al.~\cite{B}
proved an exponential improvement for every fixed number of colours.
Kim and Liu~\cite{KL} obtained the explicit base $24.24$ for three
colours. Two recent manuscripts report bases $24.10$ by a piecewise
affine refinement~\cite{LC} and $23.6$ using three simultaneous
neighbourhoods~\cite{TT}.

\begin{theorem}[\lean{51fda68f-8d17-52fb-a433-87d5413cb3a9}]\label{thm:diag}
For all sufficiently large integers $k$,
\[
 R_3(k)\le 23.501^k .
\]
\end{theorem}

The diagonal calculation has a useful feature. Shortening a target
reduces the cost of the induction even if we keep the parameters chosen
for the original triple. We quantify this saving in terms of the total
number of missing vertices.

\begin{theorem}[\lean{4a84c501-6f9b-5e83-b4bd-7ee7be13551a}]\label{thm:asym}
There is an absolute constant $C>0$ such that, for all nonnegative
integers $a,b,c$ and $n=\max\{a,b,c\}$,
\[
 R(a,b,c)\le C\,23.501^n\exp\!\bigl(-0.76769(3n-a-b-c)\bigr).
\]
\end{theorem}

When one target is small, the multinomial coefficient itself falls
more quickly than this estimate. We then vary the parameters with
the ratio of the targets.

\begin{theorem}[\lean{a3134958-02da-5406-a2ba-a0766c8702b1}]\label{thm:uniform}
There is an integer $k_0$ such that for every $k\ge k_0$ and every
integer $1\le\ell\le k$,
\[
 R(k,k,\ell)\le e^{-0.095k}\binom{2k+\ell}{k,k,\ell}.
\]
\end{theorem}

For example, Theorem~\ref{thm:asym} gives
$R(k,k,\lfloor 9k/10\rfloor)\le 21.765^k$ for all sufficiently large $k$,
since $23.501e^{-0.076769}<21.765$ and the strict inequality absorbs
$C$. At $\ell=\lfloor k/10\rfloor$ the same argument gives a base
near $11.78$, whereas Theorem~\ref{thm:uniform} gives a base below $5.44$.

\paragraph{Proof strategy.}
The two-set induction of Gupta et al.~\cite{GNNW} separates vertices
available for a clique from the common neighbours that can extend it.
We use the weighted choice of a vertex from Kim and Liu~\cite{KL}
together with the retained set of Lu and Wang~\cite{LW}.
A blue or green choice can shrink the first set while leaving the
second set intact. Its value depends on when we switch to a weighted
argument. We therefore keep track of the cost at every possible switch,
including the case in which we reach the end with the entire second
set available. Two preliminary estimates with unequal targets allow
us to charge that last set at a lower cost. Throughout, logarithms are
natural and terminating decimals denote exact rationals.
\section{A weighted pivot}\label{sec:pivot}

The argument uses two sets of vertices. We shrink the set of \emph{rows}
\(X\) as we build a clique. A second set \(Y\), the \emph{pages}, can
supply the rest of a red clique even after several steps have reduced
the other two targets on \(X\). We allow the sets to overlap. Throughout,
a neighbourhood excludes its centre.

We give the finite form of the weighted argument of Kim and Liu
\cite[Claim 5.1]{KL} used here. The point of the finite test is to
specify exactly how much of the potential each choice retains.
For integers \(N,M\ge2\) and \(0<s<1\), set
\[
 A_{xy}=\mathbf 1_{\{xy\text{ is a red edge}\}}-s,\qquad
 D(X,Y)=\max_{p,q}\sum_{x\in X,\,y\in Y}
                  A_{xy}p_x^{N-1}q_y^{M-1},\qquad F(X,Y)=D(X,Y)^N,
\]
where \(p,q\ge0\), \(\sum_X p_x^N\le1\) and \(\sum_Yq_y^M\le1\).
The maximum exists by compactness and is nonnegative. For fixed \(q\),
Hölder's inequality gives the maximum over \(p\) as the \(\ell_N\)
norm of the positive part of the row sums
\(\sum_y A_{xy}q_y^{M-1}\). Indeed one takes \(p\) proportional to
these positive parts when any is positive. Consequently \(F\) is
subadditive under unions in the row variable. Also,
\begin{equation}\label{eq:rowbounds}
 F(\{v\},Y)\le(1-s)^N|Y|^{N/M},\qquad
 F(X,Y)\ge |X|\varepsilon^N |Y|^{N/M}
\end{equation}
where the second assertion requires each row to have at least
\((s+\varepsilon)|Y|\) red neighbours in \(Y\). For this assertion
take \(q\) constant, equal to \(|Y|^{-1/M}\) when \(Y\ne\varnothing\).

\begin{lemma}[Pivot test]\label{lem:pivot}
Let \(r,u>0\). For \(h>1\) and \(\kappa>0\) write
\[
 H=s(h^{M-1}-1),\quad Z=(1+s(h^M-1))^{1/M},\quad
 \lambda=\kappa+\frac{N}{N-1}.
\]
Suppose that
\begin{equation}\label{eq:pivottest}
 (N-1)\kappa+
 \lambda\left(\frac{Z^{M-1}}{\lambda}\right)^N u+
 \kappa\left(\frac{H}{s^{1/M}\kappa}\right)^N
 \bigl(r+(1-s)^N\bigr)<NH .
\end{equation}
If \(F(X,Y)>0\) and \(F(X,Y)\ge |Y|^{N/M}\), there is a vertex
\(v\in X\) such that, writing \(X_R,X_B,X_G\) and \(Y_R\) for its
respective neighbourhoods,
\[
 F(X_R,Y_R)\ge rF(X,Y)
 \quad\text{or}\quad
 F(X_B,Y)+F(X_G,Y)\ge uF(X,Y).
\]
\end{lemma}

\begin{proof}
Take maximizing vectors and write \(D=D(X,Y)>0\). Both norm
constraints are tight. By the equality condition above and its column
counterpart, the matrix \(A_{xy}p_x^{N-1}q_y^{M-1}/D\) has row sums
\(p_x^N\) and column sums \(q_y^M\). Its entries may have either sign.
Since
\[
 \sum_x p_x^{N-1}\sum_y A_{xy}q_y^M=D\sum_y q_y^{M+1}>0,
\]
some \(v\) with \(p_v>0\) has \(\rho=\sum_{Y_R}q_y^M>s\).
Put \(U=X_B\cup X_G\), \(V=X\setminus U=X_R\cup\{v\}\) and
\(a^N=\sum_U p_x^N,\ c^N=\sum_Vp_x^N\), taking nonnegative roots.
Let \(z\) be the sum of the normalized matrix on \(U\times Y_R\),
divided by \(\rho\).

Restricting the two vectors to \(V,Y_R\) and rescaling gives
\[
 s^{1/M}(1-z)\le c^{N-1}D(V,Y_R)/D .
\]
Indeed the restricted sum before rescaling is \(\rho(1-z)\), and
the claim is immediate if \(1-z\le0\). For the other block multiply
\(q_y^{M-1}\) on \(Y_R\) by \(1+H/\rho\), leaving it unchanged
elsewhere. The new column vector has \(M\)-th power sum at most
\(Z^M\), since convexity gives
\[
 1-\rho+\rho(1+H/\rho)^{M/(M-1)}
 \le 1-\rho+\rho\bigl(1-s/\rho+(s/\rho)h^M\bigr).
\]
Testing on \(U\) now gives
\(a^N+Hz\le Z^{M-1}a^{N-1}D(U,Y)/D\).
The inequality also holds when \(a=0\), since then \(z=0\).

If both alternatives fail, row subadditivity and \eqref{eq:rowbounds}
bound \(D(U,Y)/D\) by \(u^{1/N}\) and \(D(V,Y_R)/D\) by
\((r+(1-s)^N)^{1/N}\). Multiply the first block inequality by
\(H/s^{1/M}\) and add the second. The \(z\)-terms cancel, giving
\[
 a^N+H\le \lambda a^{N-1}\alpha+\kappa c^{N-1}\beta,\qquad
 \alpha=\frac{Z^{M-1}u^{1/N}}{\lambda},\quad
 \beta=\frac{H(r+(1-s)^N)^{1/N}}{s^{1/M}\kappa}.
\]
Apply \(Nv^{N-1}w\le(N-1)v^N+w^N\) to both terms.
Since \(a^N+c^N=1\) and \((N-1)(\lambda-\kappa)=N\), the result
contradicts \eqref{eq:pivottest}.
\end{proof}

\subsection{Paying for a clique from two sets}

Write \(Q=10^{12}\), \(g=1+10^{-24}\), and \(\gamma=g^{Q^2}\).
We use \(\varepsilon=10^{-30}\). A control \((s,N,M,r,u)\) passing
Lemma~\ref{lem:pivot} admits nonnegative prices \(p,y,z\) if
\begin{equation}\label{eq:fit}
 r\ge\gamma^{-pN/M},\qquad u\ge\gamma^{-y}+\gamma^{-z}.
\end{equation}
In this and the following sections constants multiplying a vertex
count are independent of all clique targets.

\begin{lemma}[Rows and pages]\label{lem:bill}
Suppose every row has at least \((s+\varepsilon)|Y|\) red neighbours
in the pages, and for some \(C_0\ge1\)
\[
 R(a,j,k)\le C_0\gamma^{pa+P(j,k)}\qquad (1\le a\le i).
\]
Let the residual blue and green targets on the rows be \(b,c\), and let \(v,w\ge0\).
If \(|X|\ge C\gamma^v,\ |Y|\ge C\gamma^w\) for a sufficiently large
fixed \(C\), it suffices that
\begin{equation}\label{eq:bill}
 N[pi+P(j,k)]+M(yb+zc)\le Mv+Nw
\end{equation}
to obtain a red \(i\)-clique in \(X\cup Y\), a blue \(b\)-clique or
green \(c\)-clique in \(X\), or a blue \(j\)-clique or green \(k\)-clique
in \(Y\).
\end{lemma}
\begin{proof}
Equations \eqref{eq:rowbounds} and \eqref{eq:bill} ensure
\[
 F(X,Y)\ge (C_0\gamma^{pi+P(j,k)})^{N/M}\gamma^{yb+zc}.
\]
Maintain this inequality with the current \(i,b,c\), keeping \(j,k\)
fixed. A zero target ends the process. If \(F<|Y|^{N/M}\) the page
estimate applies. Otherwise Lemma~\ref{lem:pivot} and \eqref{eq:fit}
allow either a red step on both sets decreasing \(i\), or a step on
the rows alone decreasing \(b\) or \(c\). In the latter case at least
one neighbourhood retains the required fraction, since the sum
retains at least \(u\). Each step decreases \(i+b+c\). Undoing a
step adjoins the pivot whenever its colour was used to reduce the
winning target. In particular, a blue or green clique found on the
pages already has its full size.
\end{proof}

\section{The descent and its three applications}\label{sec:descent}

We first explain the bookkeeping shared by all three stages.
The density of a colour on a set of size \(m\ge2\) is its average
degree divided by \(m-1\). If red density is at least \(s+3\varepsilon\),
at least \(\varepsilon m\) rows have red degree at least
\((s+\varepsilon)m\) for \(m\ge1/\varepsilon\).
Indeed their number is at least
\((s+3\varepsilon)(m-1)-(s+\varepsilon)m\), by summing degrees.
Thus one may use the whole set as pages and retain these rows.
Every further row subset still meets the degree condition.

\subsection{The schedule}

In each stage start with a distinguished colour, called red, of
density at least \(d_*\). The choice of \(d_*\) and the treatment of
lower densities are given below. Use the preceding pruning with the
\emph{terminal} control, for which \(s+3\varepsilon\le d_*\), and
keep the resulting pages unchanged. Let \(J>0\) be the normalization
for the number of preliminary steps. After \(l\) steps write
\(t=l/J\) and \(b,c\) for the residual blue and green targets, so
\(b+c+l=j+k\). The required row exponent is
\begin{equation}\label{eq:rowbudget}
 v_l=F_0(b,c)+J\bigl(S_0-f(t)\bigr),\qquad
 w_0=F_0(j,k)+JS_0
\end{equation}
with page exponent \(w_0\). Here \(f(0)=0\) and \(f\) is continuous
and piecewise linear on \([0,t_*]\), with nonnegative nondecreasing
slopes and \(f(t_*)\le S_0\). The right-hand cell at \(t\) supplies
a control, a price \(x\), and the slope \(\sigma\).

For \(l<\lfloor Jt_*\rfloor\), test the density on the current rows.
At stages one and three test red alone. At stage two test both red
and blue. If any tested colour has density at least
\(d=s+3\varepsilon\) for the cell control, call that colour red
for this application of Lemma~\ref{lem:bill}. Use the current rows
as new pages and prune afresh. This \emph{density exit} uses the
residual targets on both sets, with \(v=w=v_l\). At stage two one
may interchange red and blue, since its \(F_0\) is symmetric in their
targets and neither has yet been decreased.

Otherwise, if \(e\) colours were tested, some vertex has total
degree greater than \((1-ed)(|X|-1)\) in the remaining colours.
For each remaining colour let \(\Delta\) be the drop in \(F_0\)
when decreasing its target by one. The cell check is
\begin{equation}\label{eq:step}
 \sum_{\rm remaining}\gamma^{-\Delta}
 \le m_0\le (1-ed)\gamma^\sigma/g .
\end{equation}
By convexity, \(J[f(t+1/J)-f(t)]\ge\sigma\), even across cell
boundaries. Thus \eqref{eq:rowbudget} decreases by at least
\(\Delta+\sigma\) for the corresponding choice of colour.
If the current required count is \(L=C\gamma^{v_l}\), the
sum of the successor counts is at most \((1-ed)L/g\).
The exponents are nonnegative, so one fixed \(C\) makes \(L/g\le L-1\).
One of the remaining colours therefore gives a large enough
neighbourhood. Restrict the rows to it and lower that target by one.
A zero target always ends the argument.

After \(\lfloor Jt_*\rfloor\) steps without a density exit, apply
Lemma~\ref{lem:bill} with the initial pages and the terminal control.
This time the page targets are \(j,k\), even though the row targets
are \(b,c\). A win in the rows extends back through the preliminary
pivots of its colour. A win using the original pages needs none of
these pivots.

\subsection{The two scalar comparisons}

The parameters \(L_0,M_0,h_0,w\) below encode the part of
\eqref{eq:bill} left after paying for \(F_0\). At a density exit
we check, at both endpoints of each cell,
\begin{equation}\label{eq:cell}
 (N+M)f(t)+N(L_0+M_0)+Mh_0x
 \le (N+M)S_0+(Nw+Mx)t .
\end{equation}
This comparison is affine on the cell. With the terminal parameters
we check only
\begin{equation}\label{eq:terminal}
 Mf(t_*)+N(L_0+M_0)+Mh_0x_*
 \le (N+M)S_0+Mx_*t_* .
\end{equation}
The floor loses at most \(Mx_*\) in the comparison after multiplying
by \(J\), since \(f\) is nondecreasing. An extra factor
\(\gamma^{x_*}\) in the required row count suffices. All controls
form a finite list. Hence a single row multiplier covers this loss,
the density exits and Lemma~\ref{lem:bill}. A further fixed multiplier
on the initial graph covers pruning and the page count. This explains
why the constants need no dependence on the number of steps.

\subsection{The first two stages}

The following prices will also serve to specify how to use other
schedules later. For the main estimates take
\[
\begin{array}{lll}
 B=.517551924261 & U=.724244751008 & V=.662987573918\\
 S=.786121666689 & K=.307712337956 & p_1=1.328503890698\\
 A=1.038494355508 & G=.657022067830 & T=1.626518256761\\
 p_2=1.510366417713 & W=.963967463531 .
\end{array}
\]
Put \(P(i,j)=\max\{Ai+Gj,Aj+Gi\}\) and define the integer exponents
\[
 E_1(i,j,k)=Q^2[Bi+(S+U)j+(S+V)k],\qquad
 E_2(i,j,k)=Q^2[P(i,j)+Tk].
\]

\begin{proposition}\label{prop:levels}
For all nonnegative integers \(i,j,k\), with absolute constants,
\begin{align}
 R(i,j,k)&\le Cg^{E_1(i,j,k)},\label{eq:first}\\
 R(i,j,k)&\le Cg^{E_2(i,j,k)}.\label{eq:second}
\end{align}
The formal statements give the forcing thresholds in
\href{https://prove2.me/theorems/22c34a5b-6b68-5b48-846f-5bdc942b0d0f}{stage one}
and \href{https://prove2.me/theorems/3934a21c-5439-504e-9de8-3c2ca5dfb7d8}{stage two}.
\end{proposition}

\begin{proof}
We use the finite checks listed below. For clarity on rounding, a
bound \(R\le L\) is proved by forcing a clique whenever the graph
order \(m\) satisfies \(L<m+1\). This includes \(m=\lfloor L\rfloor\).
A zero target is immediate.

\emph{First stage.} The initial page estimate is
\[
 R(a,j,k)\le\gamma^{p_1a+(K+U)j+(K+V)k}.
\]
In fact \(\gamma^{-p_1}+\gamma^{-(K+U)}+\gamma^{-(K+V)}\le1\).
The three bounds for the targets with one coordinate decreased
therefore sum to at most the current bound \(L\). If none of the
three neighbourhoods of a vertex suffices by induction, their sizes
sum to at most \(L-3<m-1\), a contradiction.

To show \eqref{eq:first}, induct on \(j+k\) for fixed \(i\). If red
density is below \(d_*\), some vertex has combined blue and green
degree greater than \((1-d_*)(m-1)\). The two smaller bounds sum
to at most \((1-d_*)L\), by
\(\gamma^{-(S+U)}+\gamma^{-(S+V)}\le1-d_*\).
Subtracting two gives less than \((1-d_*)(m-1)\), so at least one
neighbourhood suffices.

Otherwise run the schedule with
\[
 J=j+k,\quad F_0(b,c)=Bi+Ub+Vc,\quad
 (p,y,z)=(p_1,U+x,V+x),\quad S_0\le S .
\]
In \eqref{eq:step} use \(e=m_0=1\), since
\(\gamma^{-U}+\gamma^{-V}\le1\). For every control in this stage, \(Np_1\le(N+M)B\).
Thus at a density exit the left side of \eqref{eq:bill} is at most
\[
 (N+M)F_0(b,c)+(NK+Mx)(J-l).
\]
At the terminal step it is at most
\[
 MF_0(b,c)+NF_0(j,k)+NKJ+Mx_*(J-l).
\]
These are covered by \eqref{eq:cell} and \eqref{eq:terminal}
respectively, with \(L_0=0,\ M_0=w=K,\ h_0=1\).

\emph{Second stage.} Induct on \(k\). If red and blue densities
are both below the new \(d_*\), some green degree exceeds
\((1-2d_*)(m-1)\). The bound with green target decreased is at most
\(\gamma^{-T}L\), and
\(\gamma^{-T}\le1-2d_*\le1/2\). Hence \(\gamma^{-T}L-1<
(1-2d_*)(m-1)\), which suffices as before.

Otherwise call one of the dense colours red. Permuting the first
stage gives
\[
 R(a,j,k)\le C\gamma^{p_2a+Bj+M_0 k},
 \qquad p_2\ge S+U,\quad M_0\ge S+V .
\]
Run the schedule with \(J=k,\ F_0(b,c)=P(i,j)\),
\((p,y,z)=(p_2,W,x)\), and \(S_0\le T\).
Only green is decreased, so \(b=j,\ c=k-l,\ e=2,\ m_0=1\).
Both choices of the dense colour are covered by
\[
 Np_2\le(N+M)A,\qquad NB+MW\le(N+M)G.
\]
Indeed the density exit costs at most
\((N+M)P(i,j)+(NM_0+Mx)(J-l)\).
At the terminal step the corresponding upper bound is
\((N+M)P(i,j)+NM_0J+Mx_*(J-l)\).
Use \eqref{eq:cell} and \eqref{eq:terminal} with
\(L_0=0,\ w=M_0,\ h_0=1\).
\end{proof}

\subsection{The third stage}

Set \(D=3.157042973421\). We obtain
\begin{equation}\label{eq:third}
 R(n,n,n)\le C\gamma^{Dn},\qquad \gamma^Dg\le23.501 .
\end{equation}
For \(n\ge1\) choose a colour of density at least \(d_*=1/3\)
and call it red. Use \(J=n,\ F_0=0,\ S_0=D,\ (p,y,z)=(T,x,x)\).
Only red density is tested, with \(e=1,\ m_0=2\).
The page estimate, by \eqref{eq:second}, is
\(R(a,b,c)\le C\gamma^{Ta+P(b,c)}\).
After \(l\) steps we have \(b+c=2n-l\), so
\[
 P(b,c)=G(b+c)+(A-G)\max\{b,c\}\le(A+G)n-Gl .
\]
Writing \(L=N(T+A+G)+2Mx\) with the relevant \(x\) in each case,
we obtain the comparisons
\begin{align*}
 N[Tn+P(b,c)]+Mx(b+c)&\le Ln-(NG+Mx)l,\\
 N[Tn+P(n,n)]+Mx(b+c)&=Ln-Mxl .
\end{align*}
The first is the density exit and the second keeps the original pages.
They are covered by \eqref{eq:cell} and \eqref{eq:terminal} with
\(L_0=A+G,\ M_0=T,\ h_0=2,\ w=G\). The second comparison explains
why one must check the last step separately.

\subsection{Finite verification}\label{sec:checks}

Each of the three schedules has 380 cells and one terminal control.
The exact initial and terminal values are as follows. The second
stage uses \(M_0=1.449109240623\).
\begin{center}
\small
\begin{tabular}{@{}crrrr@{}}
\toprule
Stage & \(d_*\) & \(S_0\) & \(t_*\) & \(x_*\)\\
\midrule
1 & .544391625665 & .786121666669 & .386937648178 & 1.180320321245\\
2 & .4016935302205 & 1.626518256741 & .318437913004 & 2.118147122797\\
3 & \(1/3\) & 3.157042973421 & .403754586434 & 1.294819642236\\
\bottomrule
\end{tabular}

\medskip
\begin{tabular}{@{}crrr@{}}
\toprule
Stage & \(f(t_*)\) & terminal \(N/10^{24}\) & terminal \(M/10^{24}\)\\
\midrule
1 & .367833888040494743742139 & .2 & .313379944477\\
2 & .573310394614455682163208 & 1 & .454380959999\\
3 & .478942603213045218016570 & .0625 & .016870693149\\
\bottomrule
\end{tabular}
\end{center}

Here are details for reproducing the finite part of the proof.
The lists \texttt{Mesh.cs1}, \texttt{Mesh.cs2}, \texttt{Mesh.cs3} in the
\href{https://prove2.me/submissions/73b75f8c-8ad3-4bff-8f46-9fe7d5e0c5d1}{first-stage proof}
give each cell in the order
\[
 (\text{index},\,Q\cdot\text{width},\,Q\sigma,\,M-1,\,N-1,\,Qx).
\]
Starting at \((0,0)\), add \((h,\sigma h)\) for each width \(h\).
Check positive widths, nondecreasing slopes, both endpoint
inequalities \eqref{eq:cell}, and the final coordinates above.
For example, the first cell in stage one has width
\(.001830932876\), slope \(.875617859837\) and \(x=1.091174808966\).
In that cell the right side of \eqref{eq:cell} minus the left side,
divided by \(N+M\), equals
\[
 S_0-\sigma t-\frac{NK+Mx}{N+M}(1-t).
\]
It exceeds \(0.000164\) at \(t=0\) and \(9.99\cdot10^{-8}\) at the
right endpoint. The moment orders in stages one and two are constant within each
stage. Each cell in the third stage carries its own orders.
The \href{https://prove2.me/theorems/b46d6f67-9d05-546d-a7ac-53571c45a948}{checker definition}
contains the matching lists \texttt{Gate.rs1}, \texttt{Gate.rs2},
\texttt{Gate.rs3}, with the terminal control first and the cell controls
in order. The three linked
checks for
\href{https://prove2.me/submissions/2cf0b61e-135c-46c2-8da5-0b1c365c054a}{stage one},
\href{https://prove2.me/submissions/d5054d34-04b6-4e4d-a31e-371dfd7a5ccd}{stage two}
and
\href{https://prove2.me/submissions/de75268e-851b-4aa5-a3ae-007dd0027f82}{stage three}
cover the \(1{,}143\) pivot tests.

For specificity, put \(d=10^{76}\). To enclose a power of a
nonnegative multiple of \(1/d\), store the numerator and form
products by \(\lfloor ab/d\rfloor\) for a lower bound and
\(\lceil ab/d\rceil\) for an upper bound. Repeated squaring with
these operations encloses the required power by induction. The
checker stores the first nine entries of each control row and
reconstructs the remaining seven by directed rounding in
\texttt{Replay.decode}. In each decoded row the first two entries are \(N-1,M-1\). Divide the next
four by \(d\) to obtain \(s,r,u,h\). If the next four, also divided
by \(d\), are \(S',Z',b',k'\), the checks give
\(0<S'\le s^{1/M}\), \(Z'\ge Z\) and \(0<k'\le\kappa=H-b'\).
The next entry gives an upper bound \(k''\) for \(\kappa\).
Bound the two powers multiplied by \(u\) and \(r+(1-s)^N\)
in \eqref{eq:pivottest} using \(Z',S',k'\) and \(H\le k''+b'\).
Entries 12 and 13 bound the two bases from above, and entries 14
and 15 bound the resulting terms \(u',v'\) before multiplication by
\(\lambda,\kappa\), all on the same scale. The last entry represents
\(1-s\). The final check is
\[
 \left(k''+\frac{N}{N-1}\right)u'+k''v'< k'+Nb'.
\]
This suffices since \(NH-(N-1)\kappa=\kappa+Nb'\).

The remaining checks match each control to \eqref{eq:fit} and
\eqref{eq:step}, check \(s+3\varepsilon\le d_*\) for each terminal
control, and verify \eqref{eq:terminal} and the price comparisons
used above. For the red price the lower power uses the exponent
\(\lfloor Q^2pN/M\rfloor\) on \(g\), which only strengthens the
test. Finally, rounding powers upwards gives
\(1000g^{Q^2D+Q}\le23501\), proving the numerical part of
\eqref{eq:third}. All tests use integer comparisons after clearing
denominators.
\section{The saving for unequal targets}

\begin{proof}[Proof of Theorem~\ref{thm:diag}]
By \eqref{eq:third}, $R_3(k)\le C\gamma^{Dk}$ and
$\gamma^D g\le 23.501$. Since $g>1$, we have $C\le g^k$ for all
sufficiently large $k$. This absorbs the fixed costs of all three stages.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:asym}]
A zero target is immediate. Assume all targets are positive and choose a colour of density at least $1/3$ and call it red.
Write $(i,j,k)$ for the targets in this order. Fix $n\ge\max\{i,j,k\}$.
Our aim is to lower the starting exponent by a quantity that stays
fixed during the preliminary neighbourhood steps. Put
\[
 d_r=n-i,\qquad d_o=2n-j-k,\qquad
 \Delta=d_r+d_o,\qquad s_0=0.767700.
\]
For every cell of the third stage, and also for its terminal choice, the
parameters satisfy
\begin{equation}\label{eq:prices}
 (N+M)s_0\le NT,\qquad (N+M)s_0\le NG+Mx .
\end{equation}
These are the two integer comparisons in the
\href{https://prove2.me/submissions/f1f3ceb1-f989-438d-887e-c2bf522624e0}{asymmetric proof}.
For each of the $380$ cells one multiplies by $Q$ and compares
$767700000000(N+M)$ with the two right sides after scaling.
The terminal choice has $M/N=0.269931090384$ and $x=1.294819642236$.

Suppose that after $l$ preliminary choices the remaining blue and
green targets are $b\le j$ and $c\le k$. Then $b+c=2n-d_o-l$.
The maximum in the second-stage estimate has the useful form
\[
 P(b,c)=G(b+c)+(A-G)\max\{b,c\}
 \le (A+G)n-G(d_o+l).
\]
For the original page targets the same calculation gives
$P(j,k)\le (A+G)n-Gd_o$. Consequently, with
$L=N(T+A+G)+2Mx$, the two costs satisfy
\begin{align*}
 N\bigl[Ti+P(b,c)\bigr]+Mx(b+c)
   &\le Ln-(NG+Mx)l-(N+M)s_0\Delta,\\
 N\bigl[Ti+P(j,k)\bigr]+Mx(b+c)
   &\le Ln-Mxl-(N+M)s_0\Delta.
\end{align*}
Indeed, each right side before applying \eqref{eq:prices} saves
$NTd_r+(NG+Mx)d_o$. The second line retains the original page
targets, so it uses no saving of $NGl$.

Subtract $s_0\Delta$ from every row exponent and from the initial
page exponent. At a density exit both sets use the current row,
so the required cost falls by $(N+M)s_0\Delta$. At the terminal
step the row and the retained pages have different exponents, but
their weighted sum falls by exactly the same amount. The two
inequalities above pay for these changes. Consecutive row differences
are unchanged. Even the smallest row exponent stays nonnegative, since
\[
  D-0.478942603213045218016570-3s_0>0.
\]
The rounding terms and the fixed constants therefore work unchanged.
The resulting estimate is invariant under the initial permutation,
giving
\begin{equation}\label{eq:discount}
 R(i,j,k)\le C\gamma^{Dn-s_0(3n-i-j-k)} .
\end{equation}
Finally, $\log(1+u)\ge u/(1+u)$ for $u\ge0$, so
$s_0\log\gamma\ge s_0/(1+10^{-24})>0.76769$.
Use $\gamma^D\le 23.501$ and take $n=\max\{a,b,c\}$.
\end{proof}
\section{A uniform multinomial estimate}

For $1\leq\ell\leq k$ put $x=\ell/k$ and
\[
 H(x)=2\log(2+x)+x\log\frac{2+x}{x},\qquad H(0)=2\log2.
\]
The quantity $kH(x)$ is the leading term in the logarithm of the multinomial
coefficient. A single choice of prices gives an affine function of $x$.
We use six choices, each on an interval where it stays below $H$ by a
fixed amount.

\paragraph{The six bounds.}
For each row of the following table we have, with an absolute constant $C_0$,
\begin{equation}\label{eq:sixlines}
 \log R(k,k,\ell)\leq C_0+k(a+bx).
\end{equation}
The interval $[u,v]$ specifies where we use the bound.
The last two columns give lower bounds for $10^6(H(t)-a-bt)$ at
$t=u$ and $t=v$, respectively.

\begin{center}
\small
\begin{tabular}{@{}clrr rr@{}}
\toprule
Source & $[u,v]$ & $a$ & $b$ & Left & Right\\
\midrule
$B_1$ & $[0,.058]$    & 1.285357741003 & 4.213430576399 & 100936 & 120737\\
$B_2$ & $[.058,.148]$ & 1.352514553922 & 3.053400497337 & 120862 & 120568\\
$B_3$ & $[.148,.324]$ & 1.452549989528 & 2.376053134575 & 120780 & 102566\\
\eqref{eq:second} & $[.324,.699]$ & 1.695516423338 & 1.626518256761 & 102449 & 97649\\
$B_4$ & $[.699,.883]$ & 1.940517911102 & 1.275983467639 & 97671 & 95271\\
\eqref{eq:discount} & $[.883,1]$ & 2.389342973421 & .767700000000 & 95260 & 138793\\
\bottomrule
\end{tabular}
\end{center}

Indeed, at $(k,k,\ell)$ the maximum in \eqref{eq:second} has equal
arguments. In \eqref{eq:discount} the deficit is $k-\ell$, giving the
last line before rounding. For the other four lines we repeat the first
two stages with one cell at each stage. In each instance $B_i$ take
$A=a-G$, $T=b$, $p_2=S+U+20/Q$ and use the following prices.
The table gives $Q$ times each price, with $Q=10^{12}$.
\begin{center}
\small
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Price & $B_1$ & $B_2$ & $B_3$ & $B_4$\\
\midrule
$B$ & 290672720029 & 324161846476 & 374707556049 & 628362153655\\
$U$ & 63709158642 & 198106935246 & 376691535435 & 985003329360\\
$V$ & 2785112415205 & 1716367054346 & 1158769023381 & 467507520938\\
$S$ & 1206379321012 & 1123696087124 & 1017555778771 & 678690947255\\
$K$ & 521385421035 & 466215823262 & 399236587689 & 221085776249\\
$p_1$ & 900657217099 & 987174321799 & 1111186935200 & 1617711620368\\
$W$ & 764782296142 & 796041790188 & 843193822828 & 1079057450905\\
$G$ & 454711511113 & 487086376444 & 534825916813 & 758977892084\\
\bottomrule
\end{tabular}
\end{center}

The next table gives stages one and two in order for each $i$. We write $\xi$ for
the cell price to distinguish it from $x=\ell/k$. Use $S_0=S-50/Q$,
$M_0=w=K$ in the first stage and $S_0=T-50/Q$, $M_0=w=S+V$ in the second.
\begin{center}
\footnotesize
\setlength{\tabcolsep}{2.5pt}
\begin{tabular}{@{}ccrrrrrrr@{}}
\toprule
$i$ & Stage & $10^9 t_*$ & $Q\sigma$ & $Q\xi$ & $Qx_*$ & $10^9d_*$ & $N/Q$ & $M/Q$\\
\midrule
1 & 1&192147451&1341531533904&1485330084966&1578286461668&700720837&500000000&1049263407\\
  & 2&169544993&4350848794280&4551821380624&4690504025389&492602113&1000000000&529036591\\
2 & 1&195402486&1256262960340&1397216001714&1491025012974&674923688&1000000000&2045313113\\
  & 2&168548017&3186035422692&3380068869047&3513065727397&476400798&500000000&263669971\\
3 & 1&200282263&1146456138197&1283437756445&1378648465630&638522358&100000000&196547779\\
  & 2&167450430&2501899184627&2686640894631&2812752999782&453541583&100000000&51924457\\
4 & 1&224462088&792949034257&915254351614&1020376060941&492719135&1000000000&1574489267\\
  & 2&165147965&1373631222184&1527373061453&1637623505522&360421729&1000000000&408072727\\
\bottomrule
\end{tabular}
\end{center}

Here $f(t)=\sigma t$ on $[0,t_*]$. Thus \eqref{eq:cell} needs only the
tests at $0,t_*$, and \eqref{eq:terminal} uses $f(t_*)=\sigma t_*$.
The sixteen pivot witnesses and their checks are in
\href{https://prove2.me/submissions/26e727d7-1d56-4b80-b306-5774f3ee71ff}{the Lean proof}
under \texttt{Gate.B1} through \texttt{Gate.B4}.
For each stage the first entry of the corresponding list
\texttt{rs1} or \texttt{rs2} is the terminal witness and the second
is the cell witness. Substitution in the two stages gives the cost
$(A+G)k+T\ell$ in units of $\log\gamma$, apart from the constant
overhead. Since $\log\gamma=Q^2\log(1+Q^{-2})\leq1$, this proves
\eqref{eq:sixlines} upon taking the largest of the six overheads.

\par\ifdim\dimexpr\pagegoal-\pagetotal\relax<12\baselineskip\newpage\fi
\begin{proof}[Proof of Theorem~\ref{thm:uniform}]
The Lean proof bounds logarithms by checking powers with directed
rounding. We give a short independent rational check of the endpoint
columns. For $1\leq y\leq2$
put $z=(y-1)/(y+1)$ and
\[
 L_6(y)=2\sum_{j=0}^{6}\frac{z^{2j+1}}{2j+1}.
\]
Integrating $2\sum_{j=0}^{6}t^{2j}\leq2/(1-t^2)$ from $0$ to $z$
gives $L_6(y)\leq\log y$. For $y>2$ use recursively
$L_6(y)=L_6(2)+L_6(y/2)$. The two entries of each row are obtained by taking
$t=u,v$ in
\[
 \left\lfloor 10^6\left(2L_6(2+t)+tL_6\left(\frac{2+t}{t}\right)-a-bt\right)\right\rfloor,
\]
omitting the second term at zero. Thus the gap at every endpoint exceeds
$.0951$. Since $H$ is continuous at zero and
$H''(x)=-2/(x(2+x))<0$ for $x>0$, the gap is at least $.0951$
throughout each interval by concavity. It follows that
\[
 \log R(k,k,\ell)\leq C_0+kH(x)-.0951k.
\]

For every integer $m\geq1$, comparison with the integral of $\log t$
on $[1,m]$ gives
\[
 m\log m-m+1\leq\log(m!)\leq m\log m-m+1+\log m.
\]
Apply the lower estimate to $(2k+\ell)!$ and the upper estimate to
the three denominator factorials. Since $\ell\leq k$, we obtain
\[
 \log\frac{(2k+\ell)!}{(k!)^2\ell!}
 \geq kH(x)-3(1+\log k).
\]
Choose $k_0$ so that $C_0+3(1+\log k)\leq .0001k$ for all $k\geq k_0$.
This choice is independent of $\ell$. Subtraction and exponentiation give
\[
 R(k,k,\ell)\leq e^{-.095k}\frac{(2k+\ell)!}{(k!)^2\ell!}
 =e^{-.095k}\binom{2k+\ell}{\ell}\binom{2k}{k}.\qedhere
\]
\end{proof}
\paragraph{Comparison of the estimates.}
For fixed $0<t\le1$ and $\ell=\lfloor tk\rfloor$, the difference between
the logarithmic rates in Theorems~\ref{thm:uniform} and~\ref{thm:asym} is
\[
 (2+t)\log(2+t)-t\log t-0.095-\log(23.501)+0.76769(1-t).
\]
Its derivative $\log((2+t)/t)-0.76769$ is positive. The difference is
negative at $0.88237$ and positive at $0.88238$. For example, these signs follow from
$0\le\log y-L_6(y)\le 2z^{15}/(15(1-z^2))$ on $[1,2]$,
by integrating the remainder of the geometric series and adding the
errors under the same dyadic reduction. Thus the multinomial
estimate gives the smaller exponential rate below the unique crossing,
and the deficit estimate gives the smaller one above it. This compares
the two displayed bounds only. Individual affine estimates in the proof
can be stronger than either.
\par\ifdim\dimexpr\pagegoal-\pagetotal\relax<12\baselineskip\newpage\fi
\paragraph{Lean statements.}
The \mission{} records eight proved statements in Lean~4.33.1.
The \href{https://prove2.me/theorems/348fae30-cb25-501e-a044-05b6aa384f1f}{colouring model}
defines the forcing predicate and the first two costs.
The \href{https://prove2.me/theorems/b46d6f67-9d05-546d-a7ac-53571c45a948}{integer checker and pivot data}
specify the finite calculations.
The certificates for
\href{https://prove2.me/theorems/279c7a4c-1832-5f69-ad4a-483eca9e4688}{phase~1}~(\href{https://prove2.me/submissions/2cf0b61e-135c-46c2-8da5-0b1c365c054a}{proof}),
\href{https://prove2.me/theorems/2c1278d5-7599-5eb8-ad48-44f6a5b59787}{phase~2}~(\href{https://prove2.me/submissions/d5054d34-04b6-4e4d-a31e-371dfd7a5ccd}{proof}) and
\href{https://prove2.me/theorems/67c0c08a-6462-5b98-adcb-13be7ee6b921}{phase~3}~(\href{https://prove2.me/submissions/de75268e-851b-4aa5-a3ae-007dd0027f82}{proof})
each cover 381 rows, including the terminal row.
The two intermediate results give the
\href{https://prove2.me/theorems/22c34a5b-6b68-5b48-846f-5bdc942b0d0f}{first forcing bound}~(\href{https://prove2.me/submissions/73b75f8c-8ad3-4bff-8f46-9fe7d5e0c5d1}{proof}) and the
\href{https://prove2.me/theorems/3934a21c-5439-504e-9de8-3c2ca5dfb7d8}{second forcing bound}~(\href{https://prove2.me/submissions/d7a9eb42-eae6-4c0a-9af4-874b5d47b701}{proof}).
The final statements bound the least forcing integer in the
\href{https://prove2.me/theorems/51fda68f-8d17-52fb-a433-87d5413cb3a9}{diagonal case}~(\href{https://prove2.me/submissions/6b06b272-ee14-4c81-b575-1ffd10042c09}{proof}),
the \href{https://prove2.me/theorems/4a84c501-6f9b-5e83-b4bd-7ee7be13551a}{asymmetric case}~(\href{https://prove2.me/submissions/f1f3ceb1-f989-438d-887e-c2bf522624e0}{proof})
and the \href{https://prove2.me/theorems/a3134958-02da-5406-a2ba-a0766c8702b1}{uniform multinomial comparison}~(\href{https://prove2.me/submissions/26e727d7-1d56-4b80-b306-5774f3ee71ff}{proof}).
\paragraph{Acknowledgment.}
OpenAI Codex assisted with developing the arguments, writing and checking
the Lean formalization, and drafting the manuscript.

\end{document}